\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}\pdfgentounicode=1
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\rt}{\mathrel{\widetilde{\mathcal R}}}
\newcommand{\Rs}{\mathrel{\mathcal R^{*}}}
\newcommand{\RR}{\mathrel{\mathcal R}}
\newcommand{\GP}{\operatorname{GP}}
\newcommand{\LI}{\mathrm{LI}}
\newcommand{\CL}{\mathrm{CL}}
\newcommand{\Id}{\mathcal I}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Sing}{\operatorname{Sing}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\UU}{\operatorname{U}}

\newcommand{\Link}{\operatorname{Link}}
\newcommand{\Star}{\operatorname{Star}}
\PaperTitle{Idempotent profiles in graph products of monoids}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{2}
\PaperEditionDate{28 October 2026}
\hypersetup{pdftitle={Idempotent profiles in graph products of monoids},
 pdfauthor={Robert Barritz},pdfsubject={Preprint, Version 2; candidate results}}
\begin{document}
\PaperTitleBlock
\begin{abstract}
For a monoid, consider the equivalence relation defined by equality of
idempotent left identities. We prove that its left-congruence condition is
preserved by ordinary monoid graph products, without finiteness or Fountain
assumptions on the vertex monoids. This gives a positive answer to
Yang Dandan--Gould's Question 7.8. The proof combines their normal-form and
replacement machinery with a factorization of left-invertible prefixes whose
associated idempotents lie in a clique submonoid. It then compares arbitrary
equivalent elements through such clique profiles and a fixed corner.
We also retain a separate profile-preserving embedding theorem for vertex
embeddings that introduce no new one-sided invertible elements, together
with its finite regular-completion application.
\end{abstract}
\PaperAssuranceStatus{The principal results have \emph{candidate} status under
AIM-R v2.6 Accepted~\cite{aimr}; its established-status threshold has not been
met. The supporting arguments have received adversarial AI review at the
scopes recorded in the accompanying report. No qualified human mathematical
examination or formal verification is recorded. Repository publication and AI review are distinct from mathematical assurance.}

\section{Introduction}

Let $S$ be a monoid and $E(S)$ its set of all idempotents. Define
\[
 \Id_S(x)=\{e\in E(S):ex=x\},\qquad
 x\rt_S y\quad\Longleftrightarrow\quad\Id_S(x)=\Id_S(y).
\]
Condition $(\CL)$ says that $\rt_S$ is a left congruence. All idempotents
are used; no distinguished set of projections is selected. A monoid is
\emph{left Fountain} if every $\rt$-class contains an idempotent.

Write $\GP_\Gamma(M_v)$ for the ordinary monoid graph product over a
simple graph $\Gamma$. All vertex identities are identified, and elements
from distinct adjacent vertices commute. Yang Dandan--Gould prove that graph
products preserve left abundance and left Fountainicity, and ask whether they
preserve $(\CL)$~\cite[Theorems 5.22, 6.10 and Question 7.8]{yg}.

\begin{theorem}\label{thm:closure}
Let $\Gamma$ be any simple graph. If every vertex monoid $M_v$ satisfies
$(\CL)$, then the ordinary graph product $\GP_\Gamma(M_v)$ satisfies $(\CL)$.
\end{theorem}

The graph and the monoids may be infinite. In particular, neither an
idempotent representative in each local class nor two-sided invertibility
of every left-invertible element is assumed.

Alqahtani--Yang Dandan--Gould already characterize the congruence condition
for semigroup graph products~\cite[Theorem 5.12 and Corollary 5.13]{ayg};
see also Alqahtani's thesis~\cite[Chapter 7]{alqahtani}. For monoid vertices,
the additional obstruction in their criterion is absent, because every
element has an idempotent left identity. That semigroup construction retains
the local identities. Passing to the ordinary monoid construction additionally
collapses them; $(\CL)$ is not generally preserved by quotients. For example,
the free monogenic monoid has only one idempotent and has $(\CL)$, whereas
its quotient $\{1,a,0\}$ with $a^2=0$ has $1\rt a$ but $a\not\rt0$.
Thus identity collapse needs an argument.

Our proof uses the published monoid normal forms, truncation and idempotent
classification. We explicitly extend the proof of the source's block
replacement lemma beyond its printed Fountain context. The main additional
step separates a proper left-invertible clique factor from a unit tail when
all prefix projectors are confined to a clique. Active idempotent tests then
constrain that unit tail. Finally a directly checked corner argument reduces
arbitrary equivalent pairs to a comparison with a non-left-invertible clique.
The source already explains the easier unit-prefix situation at the opening
of Section 6; the factorization below handles proper one-sided inverses.

We also retain a separate result about embeddings. It does not require
$(\CL)$ or Fountainicity and is not a consequence of Theorem~\ref{thm:closure}.

\begin{theorem}\label{thm:embedding}
For every vertex $v$, let $M_v\subseteq N_v$ be a unital submonoid inclusion.
Suppose that
\begin{enumerate}
\item every left-invertible or right-invertible element of $N_v$ belongs to $M_v$;
\item for $c,d\in M_v$, $c\rt_{M_v}d$ if and only if $c\rt_{N_v}d$.
\end{enumerate}
Then the natural embedding
$\GP_\Gamma(M_v)\hookrightarrow\GP_\Gamma(N_v)$ preserves and reflects
$\rt$ on its old elements.
\end{theorem}

The first hypothesis excludes new elements of either one-sided type; it
does not merely preserve the invertibility of old elements. The embedding
proof and a finite regular-completion application are given after the closure
proof. The application is retained as a construction, not as a route needed
for the unrestricted theorem.

\section{Preliminaries and published tools}\label{sec:prelim}

Throughout the closure argument, $G=\GP_\Gamma(M_v)$.

Green's relation $\RR$ is equality of principal right ideals. Recall that
$x\Rs_S y$ means
\[
 sx=tx\quad\Longleftrightarrow\quad sy=ty\qquad(s,t\in S).
\]
Both relations are left congruences, and
\begin{equation}\label{eq:containment}
 \RR\ \subseteq\ \Rs\ \subseteq\ \rt.
\end{equation}
The last inclusion follows by testing the multipliers $e,1$. For idempotents,
equal profiles are equivalent to
\begin{equation}\label{eq:idempotentR}
 ef=f,\qquad fe=e,
\end{equation}
and hence to $e\RR f$. A monoid is left abundant if every $\Rs$-class
contains an idempotent. In such a monoid $\rt=\Rs$: choose idempotents
$e\Rs x$, $f\Rs y$ and use~\eqref{eq:idempotentR} when $x\rt y$.
In a regular monoid all three relations in~\eqref{eq:containment} coincide.

A \emph{syllable} is a nonidentity vertex element. A word is reduced if no
two same-vertex syllables can be brought together by adjacent graph shuffles.
Two reduced representatives of one element differ only by such shuffles
\cite[Proposition 3.8]{yg}. General word equality also allows multiplication
inside a vertex and identity deletion. A \emph{complete block} has distinct
vertices forming a clique. The first left Foata block consists of syllables
that can shuffle to the beginning. A syllable is \emph{terminally accessible}
if it can shuffle to the end. Support always means reduced support; it is
invariant and finite. Only graph adjacency, rather than accidental
commutativity, permits a shuffle.

Write $\LI$ for left invertible: $c'c=1$ for some $c'$. A proper $\LI$
element is one that is not a unit. A nonidentity idempotent is non-$\LI$:
if $le=1$ and $e^2=e$, then $e=(le)e=le=1$. Also $bc$ can be $\LI$ only
if $c$ is $\LI$. We use the following published tools from~\cite{yg}:
\begin{enumerate}
\item\label{tool:inverse} Lemma 4.1: a reduced $\LI$ word has only local
$\LI$ syllables, and every left inverse has matching reverse local inverse
syllables. Global units form the graph product of the local unit groups.
\item\label{tool:truncation} Lemma 4.2 and Proposition 4.5: an exact reduced
decomposition $w=av$ is available with $a$ locally $\LI$ and $v$ empty or
having a non-$\LI$ first block $F$; then $w\Rs aF$, taking $F=1$ if $v$
is empty. A reduced word whose first block $F$ is non-$\LI$ is $\Rs$-equivalent
to $F$.
\item\label{tool:idempotents} Definition 5.1 and Lemma 5.2, citing Costa's
classification, give every idempotent in reduced standard form
\begin{equation}\label{eq:standard}
 h=bEb',\qquad b'b=1,
\end{equation}
where $E$ is a clique of local idempotents and $b,b'$ have matching local
inverse syllables. Identity factors may be absent.
\item\label{tool:S} Definition 6.1 and Lemma 6.2: reduction of a product of
reduced words without identity-deletion steps preserves the left factor's
syllables up to same-vertex merges. The source calls this S-reduction.
\end{enumerate}
One-syllable multiplication uses Lemma 3.10 and its right-hand dual;
reduced-suffix cancellation uses Lemma 3.14. These are normal-form facts,
not cancellation laws imposed on the vertex monoids.

For $A\subseteq V\Gamma$, let $\Link(A)$ be the vertices outside $A$
adjacent to every vertex in $A$, and put $\Link(\varnothing)=V\Gamma$.
Set $\Star(v)=\{v\}\cup\Link(\{v\})$. Let $\UU_A$ be the subgroup
generated by units at vertices in $A$. The submonoid on a clique $C$ is
the coordinate product of its vertex monoids. We call an element \emph{flat}
if it belongs to such a clique submonoid. Missing coordinates are $1$.
The canonical vertex retraction $\rho_v$ is the identity on $M_v$ and sends
all other factors to $1$. It determines clique coordinates, but does not
determine arbitrary graph-product elements.

\section{Block replacement and arbitrary left contexts}\label{sec:transport}

The next lemma generalizes a proof in the source. Its statement does not
assume $(\CL)$ or Fountainicity. A labelled clique block may retain a local
identity as a placeholder at its declared vertex; identities are deleted
when interpreting the represented element.

\begin{lemma}[Generalized block replacement]\label{lem:block-replacement}
Let $a$ be a reduced word of locally $\LI$ syllables, and let
$X=x_1\cdots x_k$ be a labelled clique block. Assume that no terminally
accessible syllable of $a$ has its vertex in the declared support of $X$.
If each $x_i'$ is in the same vertex monoid as $x_i$ and $x_i\rt x_i'$
locally, then $aX\rt aX'$, where $X'=x_1'\cdots x_k'$.
\end{lemma}
\begin{proof}
We explain why the proof of~\cite[Lemma 6.8 and Corollary 6.9]{yg} uses no
Fountain assumption. This is an extension of that proof, not a quotation
of Corollary 6.9 outside its printed Section 6 context. The source's
good-suffix and extraction lemmas (5.5--5.19) concern ordinary normal forms
and local multiplication; the premise map in the accompanying source audit
records the individual dependencies.

It suffices to replace one declared $\alpha$-letter $x$ by $x'$ and test an
arbitrary idempotent $h$ fixing $aX$. For $h=1$ there is nothing to prove;
otherwise write $h=bEb'$ in reduced standard form. A word is $\alpha$-good if its reduced support is contained in
$\Star(\alpha)$ \cite[Definition 5.4]{yg}. Use the extraction of
$\alpha$-letters whose suffix beginning with that letter is $\alpha$-good
\cite[Definition 5.16]{yg}. Its two maps $\phi_\alpha$ and $\psi_\alpha$ multiply the extracted
letters and delete them, respectively; they are well defined on represented
elements by Lemma 5.19, not asserted to be homomorphisms.
The boundary setup gives $N_\alpha(aX)=\{x\}$ by Lemma 6.4(iii): an
extracted $\alpha$-letter in $a$ would make the last such letter terminally
accessible, contrary to the boundary. Consequently
\[
 \phi_\alpha(aX)=x,\qquad
 W:=\psi_\alpha(aX)=[aX\text{ with }x\text{ deleted}].
\]
Applying the two well-defined maps to $haX=aX$ gives
$\psi_\alpha(haX)=W$ and $\phi_\alpha(haX)=x$.

In the two special cases of Lemma 6.8---the word $aX$ is $\alpha$-good,
or no right inverse partner from $b'$ is extracted---Lemmas 6.5--6.7 give
matched local inverse pairs and at most one middle local idempotent. Their
product is an actual local idempotent
\[
 f=B e B',\qquad B'B=1,\qquad e^2=e,
 \qquad f^2=B e(B'B)eB'=f.
\]
Here $e=1$ is allowed, and empty extraction gives $f=1$. Lemmas 5.18--5.19
extract $fx=x$ and the same complementary factor $W$ from $haX=aX$.
The replacement part of Lemma 5.18 uses the original extraction positions;
it does not require the extracted set to stay unchanged after replacement.
Its reconstruction has the uniform form
\[
 haX=W(fx),\qquad haX_{\rm new}=W(fx'),\qquad aX_{\rm new}=Wx'.
\]
Since $x\rt x'$, we have $fx'=x'$, proving fixation of the replaced word.
The convention $f=1$ retains $W$ also in the empty-extraction case.

In the remaining case, choose the least index $j$ for which $b_j'$ is
extracted. The residual case of \cite[Lemma 6.8, arXiv pp.~30--31]{yg}
has $aX$ not $\alpha$-good, but $b_{j-1}'\cdots b_1'a$ $\alpha$-good.
Since $X$ is $\alpha$-good, $a$ is not $\alpha$-good. A reduction without
identity deletion would preserve the support of the original $a$ as well:
in Lemma 6.2 each removed original syllable is merged at the same vertex.
Thus an identity deletion must occur while successively prepending these
inverse syllables. Let $t+1$ be the first step that is not S-reducible. By Lemma 6.2, the preceding S-reduction has the form
\[
 b_t'\cdots b_1'a\ \longrightarrow\ q_t\cdots q_1\widehat a,
\]
where $\widehat a$ is obtained by deleting distinct original syllables of
$a$, and every $q_r$ is either $b_r'$ or the nonidentity same-vertex merge
$b_r'a_{s_r}$. In particular, $q_r$ has the vertex of $b_r'$.
The word $b_{t+1}'q_t\cdots q_1$ is reduced, because its vertex pattern is
that of the reduced inverse word $b_{t+1}'b_t'\cdots b_1'$.
Thus the first identity merge cannot be with a $q_r$: it must be
$b_{t+1}'a_s=1$ for an original syllable $a_s$ still in $\widehat a$.
The shuffles exposing $a_s$ cross the same vertex types in the merged and
unmerged words. Hence $a_s$ can be shuffled to the beginning of the original
$a$, and $b_{t+1}'$ can be shuffled to the end of $b_t'\cdots b_1'$.
Shuffle the matching pair in $b,b'$ and relabel, so that $b_1'a_1=1$.
This is exactly the indexed localization in the source, and does not assume
$a_1b_1'=1$ or cancellation in a vertex monoid.

Write
\[
 h=b_1h_0b_1',\qquad
 h_0=b_2\cdots b_nE b_n'\cdots b_2',\qquad a=a_1a_0.
\]
The middle word is a smaller reduced standard-form idempotent. The original
fixer equation becomes
\[
 b_1h_0a_0X=a_1a_0X.
\]
Multiplying on the left by $b_1'$, using both $b_1'b_1=1$ and
$b_1'a_1=1$, gives
\[
 h_0a_0X=a_0X.
\]
Deleting the first prefix syllable leaves each remaining suffix unchanged,
so the declared terminal boundary still holds. Induction on standard-form
length applies to $h_0,a_0X$ and gives $h_0a_0X_{\rm new}=a_0X_{\rm new}$.
Consequently
\[
 haX_{\rm new}=b_1a_0X_{\rm new},
 \qquad b_1a_0X=a_1a_0X=aX.
\]
Let $X_0$ be the original block with identity placeholders deleted.
The word $aX_0$ is reduced by Lemma 6.4(ii), and the equal word
$b_1a_0X_0$ has the same displayed length. It cannot shorten without
contradicting minimal reduced length, so it too is reduced. The common
reduced-suffix cancellation of Lemma 3.14 gives $b_1a_0=a_1a_0=a$
(with the same conclusion directly when $X_0$ is empty). Substitution in
the preceding equation proves $haX_{\rm new}=aX_{\rm new}$.

Iterate one-letter replacement. Lemma 6.4 preserves the declared setup,
including when a new letter is an identity or a nonidentity $\LI$ element.
Run the same argument in reverse to obtain equality of profiles. No
idempotent representative of an arbitrary local class was chosen; that
Fountain step first occurs in Theorem 6.10. The zero- and one-vertex total
graphs follow directly from the boundary setup and local equivalence.
Singleton blocks in larger graphs use the argument just given.
\end{proof}

\begin{lemma}[Terminal transport]\label{lem:terminal}
For arbitrary vertex monoids, let $ud$ be reduced, with $d$ a non-$\LI$
syllable at $\alpha$. If $d'\rt_{M_\alpha}d$, allowing identity or $\LI$
replacements, then $ud\rt ud'$.
\end{lemma}
\begin{proof}
Apply item~\ref{tool:truncation} to $u$ alone, writing $u=av$. If $v$ is
empty, Lemma~\ref{lem:block-replacement} applies to the one-letter block;
the boundary condition follows from reducedness of $ad$.

Otherwise let $F$ be the non-$\LI$ first block of $v$. If some vertex of
$v$ is not graph-adjacent to $\alpha$, then $d$ cannot reach the beginning
of $vd$. Every nonidentity $d'$ keeps the same reduced vertex pattern
and first block; for $d'=1$ use $v$ itself. Truncation and the left
congruence $\Rs$ give $avd\Rs aF$ and $avd'\Rs aF$.

Otherwise $\alpha$ is absent from $v$ and is adjacent to every vertex
there. The first block becomes $Fd$, so
\[
 avd\Rs aFd\rt aFd'.
\]
The replacement lemma's boundary for $F$ follows from reducedness of $av$.
A terminal $\alpha$ in $a$ would cross $v$ and merge with $d$, contradicting
reducedness of $avd$, so the boundary for $d$ holds too. If $d'$ is
nonidentity and non-$\LI$, truncate $avd'$ to $aFd'$. If $d'=1$, use
$av\Rs aF$. If $d'$ is nonidentity $\LI$, shuffle it across $v$ and use
only $\Rs$:
\[
 avd'=ad'v\Rs ad'F=aFd'.
\]
All cases give the asserted equivalence.
\end{proof}

\begin{lemma}[Transport in any left context]\label{lem:leftcontext}
Assume each vertex monoid has $(\CL)$. If $c$ is a non-$\LI$ syllable and
$c\rt d$ in its vertex monoid, then $tc\rt td$ for every $t$ in the product.
\end{lemma}
\begin{proof}
Choose reduced $t$. If no same-vertex syllable is terminally accessible,
$tc$ is reduced and Lemma~\ref{lem:terminal} applies. Otherwise shuffle
$t=ub$ with the unique such syllable $b$. Local $(\CL)$ gives $bc\rt bd$.
The product $bc$ is non-$\LI$, hence nonidentity. If $bd\ne1$, the one-letter
normal form makes $u(bc)$ and $u(bd)$ reduced, so terminal transport applies.
If $bd=1$, use that same lemma on $u(bc)$ with replacement $1$, obtaining
$u(bc)\rt u$. This is precisely $tc\rt td$. No conclusion $db=1$ is needed.
\end{proof}

Inside a clique, move each selected original non-$\LI$ letter to the far
right and include all remaining or already replaced letters in the arbitrary
left context. Lemma~\ref{lem:leftcontext} therefore permits successive
clique replacements after every left multiplication. In particular, a letter
with $\Id(c)=\{1\}$ can be deleted. Call such a letter \emph{inactive}, and
all others \emph{active}. For the broader inactive-$\LI$ boundary, if $ac=1$
then $ca$ is an idempotent fixing $c$, so inactivity forces $ca=1$. Thus $c$
is a unit, and $\Id(tc)=\Id(t)$ by right multiplication by $c^{-1}$.

\section{Clique profiles and left-invertible prefixes}\label{sec:factor}

\begin{lemma}[Exact clique profile]\label{lem:clique-profile}
Let $F=\prod_{v\in C}c_v$ be a complete block of non-$\LI$ syllables. Then
\begin{equation}\label{eq:clique-profile}
 \Id_G(F)=\left\{\prod_{v\in C}e_v:e_v\in\Id_{M_v}(c_v)\right\}.
\end{equation}
For the empty block, $\Id_G(1)=\{1\}$.
\end{lemma}
\begin{proof}
Take any reduced idempotent $h$ fixing $F$ and append the letters $c_v$ one
at a time. A same-vertex merge $bc_v$ cannot equal $1$, since that would give
a left inverse of $c_v$. There is no identity deletion or cascade. By the
one-letter normal form, the original support of $h$ survives throughout.
As $hF=F$, it lies in $C$. Reduced words on the clique $C$ are coordinate
products, so idempotence and fixation are coordinatewise. This gives the
forward inclusion in~\eqref{eq:clique-profile}; the reverse is immediate.
\end{proof}

\begin{lemma}[Unit transporter]\label{lem:star}
For $e\in E(M_v)\setminus\{1\}$ and a global unit $u$,
\[
 ueu^{-1}\in M_v\quad\Longrightarrow\quad u\in\UU_{\Star(v)}.
\]
\end{lemma}
\begin{proof}
Peel terminally accessible $\Star(v)$ syllables from a reduced unit word,
writing $u=ab$ with $b\in\UU_{\Star(v)}$ and no terminal $\Star(v)$
syllable in $a$. Since $\UU_{\Star(v)}=\UU_{\{v\}}\times\UU_{\Link(v)}$,
$beb^{-1}=f$ is a nontrivial local idempotent at $v$.
If $a$ is nonempty, $afa^{-1}$ is reduced. A reducible pair involving $f$
would expose a terminal $v$ in $a$. A pair crossing from $a$ to $a^{-1}$
would have a vertex adjacent to $v$ and to every later syllable of $a$,
exposing a terminal $\Star(v)$ syllable. Both are excluded. Internal pairs
are excluded by reducedness of $a$ and $a^{-1}$. Thus the length
$2|a|+1>1$ prevents locality at $v$, a contradiction.
\end{proof}

We will use the following consequence. If $ueu^{-1}$ is already known
to be flat, its vertex retractions are $1$ off $v$ and a nontrivial unit
conjugate of $e$ at $v$. These coordinates force the flat element into $M_v$.
The preceding flatness is essential; retractions alone do not determine a word.

\begin{samepage}
\begin{lemma}[Flat prefix factorization]\label{lem:factor}
Suppose $b'b=1$ and $bb'$ is a clique product with nonidentity idempotent
coordinates on $C$. Then
\begin{equation}\label{eq:factor}
 b=du,\qquad b'=u^{-1}d',\qquad d'd=1,\qquad bb'=dd',
\end{equation}
where $u$ is a global unit and $d,d'$ are matching clique products with
support exactly $C$. Every nonidentity coordinate of $d$ is proper $\LI$.
\end{lemma}
\end{samepage}
\begin{proof}
Put $e=bb'$. Every reduced prefix $a$ of $b$ is $\LI$. For \emph{any}
chosen left inverse $a''$, the idempotent $p=aa''$ fixes $b$, hence $pe=e$.
The nonidentity coordinates of $e$ are non-$\LI$; Lemma~\ref{lem:clique-profile}
puts every such prefix projector $p$ in the clique submonoid on $C$.

Induct through the locally $\LI$ syllables of $b$, maintaining $a=du$ with
$d$ a clique of proper-$\LI$ coordinates in $C$ and $u$ a unit. Initially
$d=u=1$. Absorb a unit next syllable into $u$. For a proper-$\LI$ next
syllable $x$ at $v$, choose local $x'$ with $x'x=1$ and a clique left inverse
$d^\ell$ of $d$. The explicit left inverse of $ax$ is $x'u^{-1}d^\ell$, so
\[
 P=du(xx')u^{-1}d^\ell,\qquad P(ax)=ax
\]
is a prefix projector, flat on $C$. Its pullback
\[
 d^\ell P d=u(xx')u^{-1}
\]
is again in that clique submonoid. Since $xx'\ne1$, the flatness and the
retraction consequence above force $v\in C$ and locality at $v$.
Lemma~\ref{lem:star} gives $u\in\UU_{\Star(v)}$. Write $u=u_vu_L$ with
$u_L\in\UU_{\Link(v)}$. Then
\[
 ax=d(u_vx)u_L.
\]
Absorb $u_vx$ into the $v$-coordinate of $d$. A product of $\LI$ factors
containing a proper-$\LI$ factor cannot be a unit: if $rs$ is a unit and
$r,s$ are $\LI$, then $s(rs)^{-1}$ is a right inverse of $r$, making $r$
a unit, and then $s$ is a unit too. Thus the updated coordinate is proper
$\LI$ and cannot disappear.

At the end use the \emph{actual supplied} $b'$ and set $d'=ub'$, rather
than replacing it by the freely chosen inductive inverse. From $b'du=1$
we get $b'd=u^{-1}$ and $d'd=1$. The any-left-inverse clause of
\cite[Lemma 4.1]{yg}, applied to the clique $d$, puts this actual $d'$ in
matching local coordinates. Thus $bb'=dd'$. A proper-$\LI$ coordinate
$d_v$ cannot have $d_vd_v'=1$, since already $d_v'd_v=1$. Hence
$\supp(dd')=\supp(d)=C$. If $C$ is empty, $bb'=b'b=1$ and $b$ is a unit.
\end{proof}

The unit tail in~\eqref{eq:factor} cannot be omitted. At nonadjacent
vertices take $p_vq_v=1\ne q_vp_v$ and a nonidentity unit $r_w$. Then
$b=q_vr_w$, $b'=r_w^{-1}p_v$ satisfy $b'b=1$ and $bb'=q_vp_v$, although
$b$ has support outside $\{v\}$. In the reverse order the nonflat element
$r_w(q_vp_v)r_w^{-1}$ has the same vertex retractions as $q_vp_v$.
These examples explain both the unit factor and the order of the locality argument.

\section{From flat pairs to arbitrary equivalent words}\label{sec:closure}

For this section all vertex monoids satisfy $(\CL)$.

\begin{lemma}[Flat-pair stability]\label{lem:flat}
Let $F_0$ be a complete block of non-$\LI$ syllables, possibly $1$. If
$F_0\rt q$, then $tF_0\rt tq$ for every global $t$.
\end{lemma}
\begin{proof}
Truncate $q\Rs bD_0$ with $b$ $\LI$ and $D_0$ a non-$\LI$ clique.
Delete inactive letters from $F_0,D_0$ to obtain $F,D$. Before each deletion,
shuffle that letter to the end of its clique and use
Lemma~\ref{lem:leftcontext}. For every $t$ this gives
\begin{equation}\label{eq:deletions}
 tF_0\rt tF,\qquad tbD_0\rt tbD,\qquad tq\Rs tbD_0.
\end{equation}
In particular $F\rt bD$. It suffices to prove $tF\rt tbD$. All retained
letters are active. Put $C=\supp(F)$, $A=\supp(D)$.

Choose $b'$ with $b'b=1$. The idempotent $bb'$ fixes $bD$, hence $F$.
Lemma~\ref{lem:clique-profile} makes it flat on $C$.
Lemma~\ref{lem:factor} gives $b=du$, $b'=u^{-1}d'$ with $d,d'$ on
$B=\supp(bb')\subseteq C$ and $d'd=1$.

For $v\in A$, choose a nonidentity $e_v\in\Id_{M_v}(D_v)$. The idempotent
$h=be_vb'$ fixes $bD$, hence $F$, so it is flat on $C$. Therefore
\[
 d'hd=ue_vu^{-1}
\]
is also flat on $C$, before any retraction is used. The retraction
consequence forces $v\in C$ and locality at $v$; Lemma~\ref{lem:star}
gives $u\in\UU_{\Star(v)}$. Thus $A\subseteq C$ and
\[
 u\in\bigcap_{v\in A}\UU_{\Star(v)}
   =\UU_{A\cup\Link(A)}=\UU_A\times\UU_{\Link(A)}.
\]
The intersection equality follows from invariant reduced support. The final
splitting uses that $A$ is a clique. For $A=\varnothing$, use
$\UU_A=\{1\}$ and $\Link(A)=V\Gamma$. Write $u=u_Au_L$. The link factor
commutes with $D$, so
\[
 bD=du_Au_LD=du_ADu_L=Hu_L,
 \qquad H=du_AD\in\prod_{v\in C}M_v.
\]
Right multiplication by the unit $u_L$ gives $bD\RR H$, still valid after
every left multiplication. No commutation of $u_L$ with $d$ is needed.

We have $F\rt H$. Test these two known clique elements with any local
idempotent at $v\in C$. Coordinatewise multiplication gives
$F_v\rt_{M_v}H_v$, with $H_v=1$ if absent. We do not apply
\eqref{eq:clique-profile} to $H$, whose coordinates may be proper $\LI$.
The original $F_v$ are non-$\LI$, so Lemma~\ref{lem:leftcontext}, one
coordinate at a time with the other clique coordinates in the left context,
gives $tF\rt tH$. Now~\eqref{eq:deletions} yields the full transfer chain
\[
 tF_0\rt tF\rt tH\RR tbD\rt tbD_0\Rs tq.
\]
This proves the assertion by~\eqref{eq:containment}. If $C$ is empty,
$B$ and $A$ are empty and $H=1$, so the same proof includes this boundary.
\end{proof}

\begin{lemma}[Corner restriction]\label{lem:corner}
In any monoid, suppose $a'a=1$, $p=aa'$, $x\rt y$ and $px=x$.
Then $py=y$ and $a'x\rt a'y$.
\end{lemma}
\begin{proof}
The first assertion follows because $p$ is an idempotent test. For any
idempotent $f$, also $afa'$ is idempotent and, on the $p$-fixed corner,
\[
 afa'x=x\quad\Longleftrightarrow\quad f(a'x)=a'x.
\]
Multiply by $a'$ for necessity, and by $a$ and use $px=x$ for sufficiency.
Apply the same equivalence to $y$. Equality of its $afa'$ tests with those
of $x$ gives equality of all $f$ tests on $a'x,a'y$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:closure}]
Take $w\rt y$ and truncate $w\Rs aF$, with $a'a=1$ and $F$ non-$\LI$
complete, possibly $1$. The idempotent $p=aa'$ fixes $aF$, hence $w$, hence
$y$. Lemma~\ref{lem:corner} gives $a'w\rt a'y$. Left compatibility of
$\Rs$ gives $a'w\Rs F$, so $F\rt a'y$. Apply Lemma~\ref{lem:flat} with
left context $za$:
\[
 zw\Rs zaF\rt zaa'y=zy.
\]
The last equality is $py=y$, not a cancellation of $aa'$. Thus $zw\rt zy$
for every $z$. All words and chosen supports are finite, even if the graph
and vertex monoids are infinite.
\end{proof}

\section{Preserving profiles through vertex embeddings}\label{sec:embedding}

We now prove Theorem~\ref{thm:embedding} without using
Theorem~\ref{thm:closure}. The natural homomorphism is injective: old
reduced words stay reduced, and equality in the larger product is the same
shuffle equivalence on their unchanged old letters.

For an old element $v$ and a vertex $\alpha$, at most one $\alpha$-syllable
of a reduced word can shuffle to its beginning. Let $c_\alpha(v)$ be that
letter if present, and $1_\alpha$ otherwise. The descriptor is invariant
under shuffles: the order of a fixed vertex's syllables is unchanged, and
front accessibility depends only on whether the preceding vertices commute.
For every idempotent $f\in N_\alpha$,
\begin{equation}\label{eq:descriptor}
 fv=v\quad\Longleftrightarrow\quad
 f c_\alpha(v)=c_\alpha(v).
\end{equation}
For $f=1$ this is immediate. If $f\ne1$ and there is no exposed letter,
$f$ creates a new initial syllable; also $f1\ne1$. If there is an exposed
letter $c$, the merge $fc$ cannot be $1$, since $fc=1$ would give
$f=f(fc)=f^2c=1$. The reduced normal form therefore gives equality exactly
when $fc=c$.

Consequently, agreement of all old local tests on old $v,u$ implies
$c_\alpha(v)\rt_{M_\alpha}c_\alpha(u)$. The local preservation hypothesis
and~\eqref{eq:descriptor} transfer this agreement to all new local tests.
The descriptor $1$ is essential when absence of a syllable has the same
old profile as an exposed letter.

\begin{proof}[Proof of Theorem~\ref{thm:embedding}]
Reflection follows because old idempotents remain idempotents. For
preservation, suppose old $w\rt u$ and take any idempotent $h$ of the
larger product. Write $h=aEa'$ as in~\eqref{eq:standard}. All syllables
of $a$ are locally left invertible and those of $a'$ locally right
invertible. The no-new-elements hypothesis makes both words old.
Thus $r=aa'$ is an old idempotent and $rh=hr=h$.

If $r$ does not fix $w$, it fixes neither $w$ nor $u$, and $h$ fixes
neither. It remains to work in the corner $rw=w$, $ru=u$. For every old
local idempotent $f$, the element $afa'$ is an old global idempotent and
\begin{equation}\label{eq:corner}
 (afa')w=w\quad\Longleftrightarrow\quad f(a'w)=a'w.
\end{equation}
Multiply by $a'$ for necessity, and by $a$ and use $rw=w$ for sufficiency.
Agreement of old global tests on $w,u$ therefore gives agreement of old
local tests on $a'w,a'u$. The descriptor argument transfers this to all
new local idempotents, without assuming left compatibility of $\rt$.

Write $E=e_1\cdots e_k$ as commuting local idempotents. For any element $t$,
$Et=t$ if and only if every $e_i$ fixes $t$: necessity uses $e_iE=E$ and
sufficiency is successive application. Hence $E$ fixes $a'w$ if and only
if it fixes $a'u$. In the corner this is equivalent to $h$ fixing $w$ or
$u$, respectively. All new global tests agree, proving preservation.
\end{proof}

\begin{corollary}\label{cor:transfer}
Under the hypotheses of Theorem~\ref{thm:embedding}, if the enlarged graph
product has $(\CL)$, then the old graph product has $(\CL)$.
\end{corollary}
\begin{proof}
Preserve the equivalence of old $x,y$, left multiply by an old $z$ in the
larger product, and reflect the resulting equivalence back.
\end{proof}

The invertibility restriction cannot simply be discarded. Embed the free
monogenic monoid $\langle a\rangle$ into the infinite cyclic group, and
free-product with $\{1,e\}$, $e^2=e$. Both monogenic factors have only the
identity idempotent, so the local inclusion preserves $\rt$. In the old
free product $ae\rt a^2e$, but the new idempotent $aea^{-1}$ fixes $ae$
and not $a^2e$. This example adds two-sided units; it does not prove that
the left- and right-invertible clauses are individually minimal.

\section{Finite vertices with \texorpdfstring{$\rt=\Rs$}{equal profile and kernel relations}}\label{sec:finite}

The following consequence records the original regular-completion application
of Theorem~\ref{thm:embedding}. Its closure conclusion is now also immediate
from Theorem~\ref{thm:closure}, since $\rt=\Rs$ implies $(\CL)$. The
construction is retained to illustrate the embedding theorem's separate use.

\begin{corollary}\label{cor:finite}
If each vertex monoid $M_v$ is finite and $\rt_{M_v}=\Rs_{M_v}$, then
$\GP_\Gamma(M_v)$ satisfies $(\CL)$.
\end{corollary}
\begin{proof}
Fix one finite vertex monoid $M$. Write $\UU(M)$ for its unit group and
$T_M$ for the full transformation monoid on $M$, using right actions
$x(fg)=(xf)g$. Let $\rho_m(x)=xm$, a faithful monoid representation. Put
\[
 N=\Sing(T_M)\ \cup\ \rho(\UU(M)),
\]
where $\Sing(T_M)$ is the set of nonbijective transformations. It is an
ideal in $T_M$, so $N$ is a submonoid. A nonunit $m$ has nonbijective
$\rho_m$: otherwise surjectivity gives a left inverse of $m$, and
finiteness makes $m$ a unit. Thus $\rho(M)\subseteq N$. The only units of
$N$ are $\rho(\UU(M))$, and finiteness makes all one-sided invertibles
units. No new elements of either type are introduced.

The monoid $N$ is regular inside itself. For a singular map $f$ of rank
$r$, choose one preimage $t(y)$ of every $y\in\im f$. Define $g(y)=t(y)$
there, and send points outside $\im f$ to one chosen $t(y_0)$. Then
$\operatorname{rank}g=r<|M|$, $fgf=f$ and $gfg=g$. Hence $g\in N$.
The represented unit group is regular too. If $|M|=1$, $N$ is simply the
trivial group.

Under this right-action convention, $\RR^N$ is kernel equality. For
singular $f,g$ with equal kernels, define $u(f(x))=g(x)$ on $\im f$ and
extend to points outside $\im f$ by the constant $g(x_0)$, for a fixed
$x_0\in M$. This is well-defined and has rank equal
to the common singular rank, so $u\in N$ and $fu=g$. Reversing the
construction gives $gv=f$ for $v\in N$. Mutual right divisibility always
implies equal kernels. Represented units form one $\RR$-class and have
the discrete kernel, which no singular map has. Consequently
\[
 \rho_a\RR^N\rho_b
 \quad\Longleftrightarrow\quad
 \ker\rho_a=\ker\rho_b
 \quad\Longleftrightarrow\quad a\Rs_M b.
\]
As $N$ is regular, $\rt_N=\RR^N$. The hypothesis $\rt_M=\Rs_M$ therefore
gives local profile preservation. Apply Theorem~\ref{thm:embedding}
vertexwise. The enlarged graph product is left abundant by
\cite[Theorem 5.22]{yg}, and so has $(\CL)$. Corollary~\ref{cor:transfer}
gives the result.
\end{proof}

The right-action convention is important: under ordinary left composition,
Green $\RR$ in a full transformation monoid is instead determined by images.

\begin{example}\label{ex:nonfountain}
The finite hypothesis in Corollary~\ref{cor:finite} need not imply
Fountainicity. Let $M=\{1,e,f,a,0\}$ have identity $1$, zero $0$, and table
\[
\begin{array}{c|ccccc}
 &1&e&f&a&0\\\hline
1&1&e&f&a&0\\
e&e&e&e&a&0\\
f&f&f&f&a&0\\
a&a&a&a&0&0\\
0&0&0&0&0&0
\end{array}
\]
Associativity follows, for example, from its faithful representation by
transformations of $\{0,1,2,3\}$ with ordinary left composition:
\[
\begin{split}
1&=(0,1,2,3),\qquad e=(0,1,0,3),\qquad f=(2,1,2,3),\\
a&=(1,3,1,3),\qquad 0=(3,3,3,3).
\end{split}
\]
The profiles of $1,e,f,a,0$ are respectively
$\{1\}$, $\{1,e\}$, $\{1,f\}$, $\{1,e,f\}$, and $\{1,e,f,0\}$.
Thus $\rt$ is equality; by~\eqref{eq:containment}, so is $\Rs$.
The class $\{a\}$ has no idempotent. This example separates the two
hypotheses; it is not a separate novelty or minimal-order claim.
\end{example}

The equality $\rt=\Rs$ is a real restriction. Indeed, any embedding into
a regular monoid preserving old $\rt$ would force it: equivalent old
elements become $\RR$-related, and restriction of their cancellation
equalities to old left multipliers gives $\Rs$ in the old monoid.
Thus profile-preserving regular completions cannot provide this route for
arbitrary $(\CL)$ monoids.

\section{Scope, further extensions, and assurance}

\subsection*{Scope and further directions}
Theorem~\ref{thm:closure} covers arbitrary simple graphs and arbitrary
$(\CL)$ vertex monoids in the ordinary monoid construction. Its left-right
dual and its free-product and restricted-direct-product cases are routine
consequences, not separate contributions. The embedding theorem concerns
full idempotent profiles under its two explicit local hypotheses.
General profile-preserving Fountain completions remain a separate question;
no general completion or nonexistence result follows here.

\subsection*{Research standard, status and verification}
Preparation follows AIM-R v2.6 Accepted~\cite{aimr}. The principal results
remain candidates and have not met its established-status threshold.
The general arguments are written proofs with explicit published normal-form,
inverse-word and idempotent-classification premises. The replacement lemma
is justified as a generalization of an inspected source proof, rather than
an unrestricted theorem quoted from its printed Fountain setting. The
accompanying Verification and Reproducibility Report maps the actual review
and the manuscript's affected checks. No finite experiment supplies a
universal proof.

\subsection*{AI assistance and actual human assessment}
Codex (OpenAI) assisted with derivation, source checking and writing.
Claude (Anthropic) and ChatGPT (OpenAI) provided adversarial AI review at
the respective scopes recorded in the report; ChatGPT reviewed the
full manuscript and unrestricted argument. Robert Barritz directed the research and reviews
and retains correction responsibility. No qualified human proof examination
or formal verification is recorded.

\subsection*{Tools and computational resources}
\noindent\textbf{Tool and Computational Resource Disclosure.}
The general arguments require no solver or numerical computation.
Python~3 uses exact integer/function operations to check
Example~\ref{ex:nonfountain}. The report distinguishes that finite check
from written proof inspection and gives the reproduction requirements.

\subsection*{Reproducibility and supporting material}
The accompanying
\nolinkurl{GP_PROFILES_SUPPORT_V2.zip} provides the manuscript sources, source-premise map, coverage record and
Verification and Reproducibility Report (\nolinkurl{VERIFICATION_REPORT.md}).
Start with \texttt{README.md}; proof inspection, the displayed finite replay
and file-identity checks are distinct routes. The full primary sources are
identified by public locators; its manifest binds identities without certifying
mathematical correctness.

\subsection*{Reuse and corrections}
Original text and original supporting code are offered under CC0~1.0;
third-party material retains its applicable rights and notices.
Reports should identify this version and the affected statement and may
be sent through \url{https://tally.so/r/XxVr7O}. Robert Barritz is responsible
for handling corrections under AIM-R. Earlier editions will be preserved, and substantive corrections will be linked
to the versions they affect.

\end{document}